\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=0.90in]{geometry}
\usepackage[hidelinks]{hyperref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newtheorem{theorem}{Theorem}
\newcommand{\sh}{\operatorname{sh}}
\PaperTitle{Connected collisions of $P$-partition generating functions}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{8 November 2026}
\hypersetup{pdftitle={Connected collisions of P-partition generating functions},pdfauthor={Robert Barritz}}

\begin{document}
\PaperTitleBlock
\begin{abstract}
We construct two connected, nonisomorphic naturally labeled posets on twelve
elements with the same $P$-partition generating function and Greene shape
$(3,2,2,1^5)$. The two posets arise by attaching a lower element in two ways to
the same height-two poset. Equality follows by grouping colorings of three
upper vertices and cancelling a two-term difference between the two groups
of attachments. The construction extends to connected pairs of shape
$(h,2,2,1^k)$ for every $h\ge 3$ and $k\ge 5$.
This gives nonuniqueness in a range of the shape family singled out by
Liu and Weselcouch.
\end{abstract}
\PaperAssuranceStatus{The results are provisional. The proofs are given here,
and exact computations check the seed coefficients and the polynomial identity
used in the construction. The general family relies on the written argument.
No human mathematician has examined the mathematics. Examination by a
qualified mathematician or complete mechanical checking is still needed
before the results can be treated as established.}

\section{Introduction}
For a finite poset $P$ with a natural labeling, its $P$-partition generating
function is
\[
K_P(\mathbf{x})=\sum_{f:P\to\mathbb{Z}_{>0}\ \mathrm{weakly\ order\ preserving}}
\prod_{v\in P} x_{f(v)}.
\]
Natural labels increase along strict comparisons, so this weak-map definition
depends only on the order. Write $c_r(P)$ for the maximum number of vertices in
a union of $r$ chains, with $c_0(P)=0$. The Greene shape $\sh(P)$ has parts
$c_r(P)-c_{r-1}(P)$, with trailing zeros omitted. Its first part is the height
and its number of parts is the width \cite{Greene,LW}.

Liu and Weselcouch show that $K_P$ determines the Greene shape
\cite[Corollary~3.12]{LW}. They construct nonisomorphic pairs with equal
$K_P$ for shapes containing $(3,3,1)$ or $(2,2,2,2)$
\cite[Theorem~5.5]{LW}. They leave open whether any such pair exists for
each shape $(\lambda_1,2,2,1,\ldots,1)$ \cite[\S1 and end of \S5]{LW}.
For $(2,2,2,1^k)$, uniqueness follows from \cite[Corollary~1.2]{HeightTwo}.
In the sources examined we found no earlier examples, connected or
disconnected, in the range of Theorem~\ref{thm:main}. Connectedness matters
because the enumerators of connected naturally labeled posets are
irreducible \cite[Theorem~4.19]{LWPower}.

\begin{theorem}\label{thm:main}
For every pair of integers $h\ge 3$ and $k\ge 5$ there are connected,
nonisomorphic naturally labeled posets $P,Q$ such that
\[
\sh(P)=\sh(Q)=(h,2,2,1^k) \qquad\text{and}\qquad K_P=K_Q.
\]
For $h=3$ and $k=5$ the construction has twelve vertices.
\end{theorem}

We first specify two attachments to an eleven-vertex height-two base. To
compare their enumerators, fix the color of the added lower vertex and the
multiset of colors on the three upper vertices. The product of two column
sums agrees, leaving only the diagonal terms to compare. Their difference
is the vanishing determinant in \eqref{eq:cancel}. The conditional equality
lets us add common attachments while keeping the orders connected.

\section{The twelve-vertex pair}\label{sec:seed}
In both orders, a vertex $\ell$ lies below each element of the antichain
$U=\{1,2,3\}$. The core is $\{\ell\}\cup U$. The other eight vertices form
an antichain $A$. Each $v\in A$
has a nonempty upper neighborhood $E(v)\subseteq U$. Call $v$ marked if
$\ell<v$. The two orders are specified by Table~\ref{tab:seed}. There are
no other comparisons. The indices of $U$ describe columns in the table.
A natural labeling can list $\ell$, then $A$, then $U$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Upper neighborhood & $P$ & $Q$ \\
\midrule
$\{1\}$ & $(0,1)$ & $(0,0)$ \\
$\{2\}$ & $(0,0)$ & $(1,0)$ \\
$\{3\}$ & $(1,0)$ & $(0,1)$ \\
$U\setminus\{1\}$ & $(0,2)$ & $(0,1)$ \\
$U\setminus\{2\}$ & $(1,0)$ & $(2,0)$ \\
$U\setminus\{3\}$ & $(2,1)$ & $(1,2)$ \\
\bottomrule
\end{tabular}
\caption{Numbers of marked and unmarked vertices, in that order.}
\label{tab:seed}
\end{table}

Both orders are connected since each attachment meets $U$ and $\ell$ is
below $U$. They have four marks each. The pairs of marked and unmarked
neighbors of the upper columns in both orders are
\begin{equation}\label{eq:degrees}
D_1=(3,2),\qquad D_2=(2,3),\qquad D_3=(2,2).
\end{equation}
By \eqref{eq:degrees}, each upper vertex lies above at least four
attachments. An antichain meeting $U$ therefore omits at least four
vertices of $A$ and includes at most three upper vertices.
An antichain containing $\ell$ has at most
five vertices, since it excludes the marked vertices and $U$. Thus $A$ is
the unique maximum antichain. Every three-chain uses $\ell$, and a
three-chain exists. There is no four-chain. The Greene shape has eight
parts, first part three, and second part at most two, since two chains can
cover at most five vertices. Its total size twelve forces the remaining
parts to be $2,2,1^5$.

An isomorphism must preserve the unique maximum antichain. In the
induced complement of $A$, $\ell$ is the only nonmaximal vertex. Thus an
isomorphism fixes $\ell$ and preserves markedness. The distinct vectors in
\eqref{eq:degrees} force each upper column to correspond to the same
column. The singleton rows of Table~\ref{tab:seed} differ, so the orders
are nonisomorphic. If we instead delete $\ell$ and forget the marks, the
two tables agree after exchanging columns $1$ and $2$. The two orders
therefore have isomorphic height-two bases.

\section{Equality of the generating functions}\label{sec:equality}
Restrict the colors to an arbitrary finite alphabet. Fix the color $d$ of
$\ell$ and three sorted color slots $a\le b\le c$ for $U$. If $d>a$, no map
with these data is allowed. Otherwise let $S_y=x_1+\cdots+x_y$, with
$S_0=0$. For $C=M,N$, where $M$ denotes marked and $N$ unmarked, put
\[
L_M(y)=S_y-S_{d-1},\qquad L_N(y)=S_y.
\]
An attachment in group $C$ whose smallest upper-neighbor color is $y$
contributes $L_C(y)$. Assign the low and high slots to columns $i$ and $j$
with $i\ne j$. The attachments meeting $i$ have upper bound $a$. Those
with neighborhood $\{j\}$ have upper bound $c$. The remaining attachments
contain the middle column and have upper bound $b$.

Write $f_C=L_C(a)/L_C(b)$ and $g_C=L_C(c)/L_C(b)$. These fractions are
defined in the rational function field because $b\ge d$. After taking
out the common factor $L_M(b)^4 L_N(b)^4$, the total over the six slot
assignments is
\begin{equation}\label{eq:offdiag}
\sum_{i\ne j}F_iG_j
=\left(\sum_i F_i\right)\left(\sum_j G_j\right)-\sum_i F_iG_i,
\quad F_i=f_M^{D_i^M}f_N^{D_i^N},\quad
G_j=g_M^{s_j^M}g_N^{s_j^N},
\end{equation}
Here $D_i=(D_i^M,D_i^N)$ is the degree vector and $s_j=(s_j^M,s_j^N)$ is
the singleton vector, with marked and unmarked coordinates. This counts slot
assignments even when two slots have equal colors. Each actual coloring
then occurs with multiplicity equal to the product of factorials of the
color multiplicities, common to both orders.

The first product in \eqref{eq:offdiag} agrees by \eqref{eq:degrees} and
the common multiset of singleton vectors. For the diagonal, the three
terms in $P$, after removing $f_M^2 f_N^2$, are $f_Mg_N,f_N,g_M$. In $Q$
they are $f_M,f_Ng_M,g_N$. The difference is
\begin{equation}\label{eq:cancel}
(f_M-1)(g_N-1)-(f_N-1)(g_M-1)=0.
\end{equation}
Indeed, $f_C-1=(S_a-S_b)/L_C(b)$ and
$g_C-1=(S_c-S_b)/L_C(b)$ for both groups $C$. Both products in
\eqref{eq:cancel} thus have numerator $(S_a-S_b)(S_c-S_b)$ and
denominator $L_M(b)L_N(b)$. This proves equality for each fixed
$d$ and upper multiset after restoring the common core weight and
accounting for repeated slots. Summing gives equality on every finite
alphabet, hence $K_P=K_Q$.

\section{Connected extensions}\label{sec:family}
For $k\ge 5$, add $t=k-5$ marked vertices to $A$ in each order, each with
upper neighborhood $U$. With the colors fixed as in Section~\ref{sec:equality},
the additional weight is the same factor $L_M(a)^t$ in every slot
assignment. Thus equality persists. All the new vertices are connected to
the core. The upper degree vectors in \eqref{eq:degrees} gain $(t,0)$
and remain distinct, and the singleton discrepancy remains. The enlarged
$A$ is still the unique maximum antichain. An antichain meeting $U$ now
omits at least $4+t$ vertices of the enlarged $A$, while one containing
$\ell$ can still use only the four unmarked attachments.
Every three-chain still contains $\ell$. The width is $8+t$, the total
size is $12+t$, and the same chain-union argument yields $(3,2,2,1^k)$.

For $h\ge 3$, put a common chain of $h-3$ elements below all vertices of
each padded order, using the ordinal-sum operation from the proof of
\cite[Theorem~5.5]{LW}. Every naturally labeled linear extension now begins
with the increasing chain, and its descent positions in the original
order shift by $h-3$. The fundamental expansion by descent sets
\cite[Theorem~2.3]{LW} therefore preserves equality. The chain is the first
$h-3$ successive least vertices, so the two orders remain nonisomorphic.
For every $r\ge1$, a maximum union of $r$ chains gains exactly $h-3$
vertices. The upper bound follows by removing the new chain and the lower
bound follows by appending it below one of the original chains. Only the
first part of the shape increases. This proves Theorem~\ref{thm:main}.

\clearpage
\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The theorem concerns $h\ge3$ and $k\ge5$. The cases with smaller $k$ and
the least size of a collision in this shape family remain separate
questions. By inspection, the pair drawn in \cite[Fig.~4(b)]{ADM} and
\cite[Fig.~3(b)]{AAM} has ten vertices and shape $(3,3,3,1)$. This shape
contains $(3,3,1)$ and lies outside the family above. An exact mismatch
computation and the alignment argument in the report rule out one
application of \cite[Lemma~5.2]{LW} to produce the twelve-vertex pair under
any relabeling. The formal difference of the two Hasse digraphs lies in the
linear span of cyclic inclusion--exclusion relations by \cite[Theorem~2]{Feray}.
The support's calculation concerns only the single-application criterion.

\subsection{Research standard, status and verification}
The author's own published research and verification protocol is the
\emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R),
version 2.6, editorial edition 2 \cite{AIMR}. Theorem~\ref{thm:main} is a
candidate theorem supported by the written proof. Exact computations
compare the seed's 2,048 coefficients in each of the monomial and fundamental
bases and independently check the conditional polynomial identity. A bounded
test of padded orders checks the construction on selected parameters. The
general family rests on Section~\ref{sec:family}'s argument.

\subsection{AI assistance and actual human assessment}
OpenAI Codex carried out the construction, proof development, exact checks,
source comparison, and drafting. Separate project-aware Codex sessions
examined the seed and the general argument. Claude (Anthropic) provided
adversarial AI review of the original Version 1 manuscript and support.
Robert Barritz directed the project and retains responsibility for release
and corrections. No author proof check is recorded, and no human
mathematician examined the mathematics.

\subsection{Tools and computational resources}
The checks use Python 3.14 and exact integer arithmetic. They count chains
of ideals and linear-extension descents and expand a polynomial in four
color-range variables. The general proof has no proof-assistant verification.

\subsection{Reproducibility and supporting material}
The versioned record for the paper and support is \href{https://doi.org/10.5281/zenodo.24057768}{doi:10.5281/zenodo.24057768}.
In \path{Connected_collisions_P_partitions_V1_support.zip} see
\path{README.md} and \path{assurance/PUBLIC_RESEARCH_ASSURANCE.md}.
The Verification and Reproducibility Report is at\newline
\path{report/Verification_and_reproducibility_report_V1.pdf}.

\subsection{Reuse and declarations}
The intended license for original text, software and data is CC0 1.0
Universal. Cited works retain their applicable rights.

\subsection{Corrections}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Released editions will be preserved and
substantive corrections linked to the affected version under the process
in \cite{AIMR}.

\end{document}